\documentclass[11pt]{amsart}
\usepackage{aranstyle}
\RequirePackage{amssymb,amsmath,mathtools}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\backmattersection}[1]{\section*{#1}}
\newcommand{\nocompetinginterests}{The author declares no competing interests.}
\newcommand{\nofunding}{This research received no specific funding.}
\title[Daley's Conjecture on Departure Variance]{A Proof of Daley's Conjecture on Departure Variance in the \(M/G/1\) Queue}
\author{Aran S. Ziegler}
\address{Auckland University of Technology, Auckland, New Zealand}
\email{aran@ziegler.co.nz}
\date{1 January 2027}
\thanks{Version 1. ORCID: \href{https://orcid.org/0009-0004-8313-9696}{0009-0004-8313-9696}.}
\hypersetup{pdftitle={A Proof of Daley's Conjecture on Departure Variance in the M/G/1 Queue},pdfauthor={Aran S. Ziegler}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\DeclareMathOperator{\Var}{Var}

\begin{document}
\begin{abstract}
We prove Daley's 1975 conjecture on the departure process of a stationary
\(M/G/1\) queue. For arrival rate \(\lambda>0\) and nonnegative service
times of finite positive mean below \(1/\lambda\), the number of departures
in a window of length \(t\) has variance \(\lambda t\) for every \(t>0\)
if and only if service times are exponential. The proof rewrites the
departure transform as an identity for the deviation of a single function
from a constant. A strict sign near zero would persist to infinity.
Ruling this out forces the second service moment to be finite and fixes its
value. An iteration at smaller arguments then determines the entire
service law. The equivalence for strictly positive service at unit arrival
rate in the regenerative occupation model is formalised in Lean~4.
\end{abstract}
\maketitle

\section{Introduction}
A Poisson stream of customers passes through a single server. Suppose
that, for every window length, the departure count has the same variance
as the arrival count. Does this second-order observation determine the
service law?

For exponential service, Burke's theorem \cite{Burke} gives the stronger
conclusion that the stationary output is Poisson. Finch \cite{Finch}
proved that Poisson output characterises exponential service. Daley
\cite[Section~3, p.~188]{Daley} asked whether equality of the variance functions
alone suffices. His result for the \(GI/M/1\) queue concerns the reverse
problem of identifying the input law. Hautphenne, Kerner, Nazarathy and
Taylor \cite[Sections~3.1--3.2]{HKNT} obtained a necessary condition from the
asymptotic variance intercept and explained why that condition alone
cannot settle the conjecture. Whitt and You \cite{WY} studied the
departure variance in heavy traffic. Here we use the variance at all
time scales at a single fixed traffic intensity.

Start a queue with an arrival to an empty system at time zero and
continue the process indefinitely. Write \(C\) for the time of the next
arrival finding the system empty, \(N(a,b]\) for the number of
completions in \((a,b]\), and \(\E_*\) for expectation at this start.
Define the occupation law of the count \(D_*(t)\) by
\begin{equation}\label{occup}
 \E f(D_*(t))=\frac{1}{\E_*C}\E_*\int_0^C f\bigl(N(r,r+t]\bigr)\,dr
\end{equation}
for nonnegative \(f\). The counting window can extend beyond the cycle.
Throughout, the server works whenever customers are present and serves
them in order of arrival.

\begin{theorem}[Regenerative formulation]\label{thm:occ}
Let arrivals be Poisson of rate one and services be independent copies
of \(S>0\) almost surely, independent of arrivals, with
\(\rho=\E S<1\). Then \(\Var D_*(t)=t\) for every \(t>0\) if and only if
\(S\) is exponential of mean \(\rho\).
\end{theorem}

Theorem~\ref{thm:occ} is the version formalised in Lean~4. The following
stationary formulation also allows instantaneous service.

\begin{corollary}[Daley's conjecture]\label{thm:main}
Consider a stationary, work-conserving, first-come, first-served
\(M/G/1\) queue with Poisson arrival rate \(\lambda>0\).
The service times are independent copies of a nonnegative random variable
\(S\), independent of arrivals, with \(0<m=\E S<1/\lambda\).
Let \(D(t)\) count all completions in \((0,t]\), including multiplicities.
Then
\[
   \Var D(t)=\lambda t\quad\text{for every }t>0
   \quad\Longleftrightarrow\quad
   \Prob(S>x)=e^{-x/m}\quad\text{for every }x\ge0 .
\]
\end{corollary}

The key is to use the same service transform in three places in the
classical departure formula. A change of variable makes two of its
arguments add up to the third. This gives a positive recursion that
transports a sign from small to large arguments, and whose behaviour
near zero determines the service law without a higher moment assumption.

\section{From count variance to a transform identity}\label{sec:queue}
Measure time in units of \(1/\lambda\), so that the arrival rate is one.
For now \(S\) denotes the rescaled service time and
\(\rho=\E S=\lambda m\in(0,1)\). Put
\[
  G(u)=\E e^{-uS},\qquad
  h(u)=\frac{1-G(u)}{uG(u)}\quad(u>0).
\]
We derive the form of the classical transform that we need, including
the passage from ordinary time to departure epochs. Compare
\cite[eq.~(3.1)]{Daley}, \cite[eqs.~(18)--(21)]{HKNT} and
\cite[Theorem~4.1]{WY}, the last of which attributes the departure-epoch
transform to Tak\'acs.

\subsection{A typical departure}
A cycle runs from an arrival finding the system empty up to, but
excluding, the next such arrival. Write \(K\) for its number of departures
and \(C\) for its duration. Attach to each customer the arrivals during
its service as offspring. We may reveal each service requirement when
service starts. By the strong Markov property of the Poisson input at service starts,
the offspring counts are independent mixed Poisson variables of mean
\(\rho\). Thus generation \(j\) has expected size \(\rho^j\), starting
with one customer. The expected busy time is \(\rho\E_* K\), since whether
service \(i\) is reached is determined before its duration is revealed.
The following idle time has mean one. Hence
\[
   \E_* K=\frac1{1-\rho},\qquad \E_* C=\rho\E_* K+1=\E_* K .
\]

Extend the construction under \(\E_*\) to independent cycles indexed by
\(\Z\), cycle zero starting at time zero. Let \(I_j\) be the time
interval of cycle \(j\) and \(\theta_r\) shift the time origin to \(r\).
For a nonnegative path functional \(F\), define the occupation law by
\[
  \E F=\frac{1}{\E_* C}\E_*\int_{I_0} F(\theta_r\omega)\,dr .
\]
Indeed, for bounded \(F\), shifting by \(a>0\) changes the integral by
the integral over \([C,C+a)\) minus that over \([0,a)\). These have
equal expectations by the shift of the cycle index. This is the
stationary regenerative construction, as in
\cite[Ch.~VI, Section~2, Theorem~2.1, (2.1)]{Asmussen}. To see uniqueness for bounded
observations of its future, start at the first regeneration. The
integrals over successive cycles are integrable functions of the
shifted sequence of independent cycles. The ergodic theorem and the
law of large numbers for cycle lengths give the displayed ratio as
the time average. The first and last incomplete cycles are negligible
since the first regeneration is finite almost surely by the negative drift
of workload while busy, and the \(j\)-th
cycle length divided by \(j\) tends to zero. In a stationary queue
the expected time average equals \(\E F\). Truncation gives the
nonnegative case. In particular \eqref{occup} gives the stationary
window law. Applying it separately to truncated counts and truncated
squares and taking increasing limits identifies both moments, even
before their finiteness is known.

Order departures by customer, including at a tie. Give departure \(i\)
at time \(d_i\) a mark \(M_i\) recording the queue just after it and
the subsequent departures relative to it. Define its typical law by
\[
  \E^\circ f(M)=\frac{1}{\E_* K}\E_*\sum_{d_i\in I_0}f(M_i).
\]
For any nonnegative measurable \(f\) of time and mark we have
\begin{equation}\label{camp}
  \E\sum_i f(d_i,M_i)=\int_{\R}\E^\circ f(r,M)\,dr .
\end{equation}
In the occupation integral on the left, group \(f(d_i-r,M_i)\) by
the cycle \(I_j\) of \(d_i\). Reindex each summand so that \(I_j\)
becomes cycle zero. The integral over \(I_0\) then runs over \(I_{-j}\).
These intervals partition the line, and \(\E_* K/\E_* C=1\).
Tonelli's theorem proves \eqref{camp}. In particular \(\E D(t)=t\).

Let \(Q\) be the number left by a typical departure. Exactly one
departure per cycle leaves the system empty, so
\(\Prob^\circ(Q=0)=1-\rho\). With \(p=\Prob(S=0)\), the next
departure occurs at the same instant with probability \(\rho p\).
Indeed the next service is fresh when \(Q>0\), and an idle period
intervenes when \(Q=0\). If \(\Var D(t)=t\), then by \eqref{camp}
\[
 t^2=\E[D(t)(D(t)-1)]\ge 2t\rho p ,
\]
by counting both orders of every consecutive tied pair. Letting
\(t\downarrow0\) gives \(p=0\). Henceforth services are strictly positive.

\subsection{Discounted future departures}
Under the typical law, the state just after the next departure has
the same law as \(Q\). Replacing each state in the cycle sum by its
successor exchanges the first state of this cycle for that of the
next. Conditional on the current state \(n\), the next state is
\((n-1)^++A_S\), where \(A_S\) given \(S\) is Poisson with mean \(S\).
At zero we first wait for an arrival and exclude it from \(A_S\).
These fresh-input assertions hold in the cycle sum because membership
of the current departure in the busy period is decided by that departure.
Thus, for \(0<z<1\), the generating function \(\pi(z)=\E^\circ z^Q\)
satisfies
\[
 \pi(z)=G(1-z)\bigl(\pi(z)/z+(1-\rho)(1-1/z)\bigr).
\]
Since \(1-G(v)\le\rho v\), we have \(G(1-z)>z\), giving
\begin{equation}\label{pgf}
 \pi(z)=\frac{(1-\rho)(1-z)G(1-z)}{G(1-z)-z}.
\end{equation}

Fix \(u>0\). Starting just after a departure leaving \(n\) customers,
let \(T_k\) be the time to the \(k\)-th subsequent departure and put
\[
  H_n=\E_n\sum_{k\ge1} e^{-uT_k},\qquad
  A=\frac{G(u)}{1-G(u)} .
\]
Since \(T_k\) dominates the sum of \(k\) independent service times,
\(0\le H_n\le\sum_{k\ge1}G(u)^k=A\). Conditioning on the next service gives
\[
 H_n=G(u)+\E[e^{-uS} H_{n-1+A_S}]\quad(n\ge1),\qquad
 H_0=\frac{H_1}{1+u}.
\]
Let \(z=z(u)\in(0,1)\) solve \(z=G(u+1-z)\). The right side maps
\([0,1]\) into \((0,1)\) and is \(\rho\)-Lipschitz by the mean value
bound on the exponential. Since \(\E[e^{-uS}z^{A_S}]=z\), the sequence
\(A+Bz^n\) satisfies the positive-state equations. The idle-time equation
gives \(B=-uA/(u+1-z)\). Two bounded solutions have sup-norm difference
at most \(G(u)\) times that difference, hence coincide. Averaging gives
\begin{equation}\label{disc}
 H(u):=\E^\circ\sum_{k\ge1}e^{-uT_k}
     = A\left(1-\frac{u\pi(z)}{u+1-z}\right).
\end{equation}

\subsection{The variance condition}
Let \(U\) be the expected counting measure of the \(T_k\) under the
typical law. Its Laplace transform is \(H(u)\). By \eqref{camp},
counting each pair at its earlier departure gives
\begin{equation}\label{pairs}
 \E[D(t)(D(t)-1)]=2\int_{(0,t]}(t-v)\,U(dv).
\end{equation}
For a separation \(v\), the earlier departure has \(t-v\) available
units of time. The bound \(H(u)\le A\) ensures local finiteness.
If the variance is \(t\), the left side is \(t^2\). Integrating against
\(e^{-ut}\,dt\) over \(t>0\) and using Tonelli gives
\(2/u^3=2H(u)/u^2\). Conversely, \(H(u)=1/u\) for all \(u>0\)
implies that \(U\) is Lebesgue measure by uniqueness of Laplace
transforms. For completeness, tilt both measures by \(e^{-v}\) and
push them forward by \(v\mapsto e^{-v}\). The resulting finite measures
on \([0,1]\) agree on monomials, hence on continuous functions by
polynomial approximation. Undoing the change and tilt proves the claim.
Now \eqref{pairs} gives the variance at every \(t\). By \eqref{disc},
the desired condition is therefore equivalent to
\begin{equation}\label{eq:h}
  h(u)=1-\frac{u\pi(z)}{u+1-z},\qquad z=G(u+1-z)\quad(u>0).
\end{equation}

\section{Rigidity of the service transform}\label{sec:rigid}
The exponential law of mean \(\rho\) has \(h\equiv\rho\). We show
that \eqref{eq:h} forces this constant solution. Write
\(g=h-\rho\), and for \(t>0\) put
\[
 z=G(t),\qquad y=1-z,\qquad s=t-y.
\]
Both \(y\) and \(s\) belong to \((0,t)\), since \(0<y\le\rho t\).
We have \(z=G(s+1-z)\), so \(z\) is exactly the root in
\eqref{eq:h} for \(u=s\). Conversely each \(u>0\) arises this way by
taking \(t=u+1-z(u)\).

By \eqref{pgf} and the definition of \(h\),
\[
 \pi(z)=\frac{1-\rho}{1-zh(y)},\qquad
 \frac{s}{t}=1-zh(t),\qquad
 1-zh(y)=\frac{G(y)-z}{yG(y)}>0 .
\]
Subtracting \(\rho\) in \eqref{eq:h} thus gives
\[
 g(s)=(1-\rho)\frac{z\{h(t)-h(y)\}}{1-zh(y)} .
\]
Equivalently, for every \(t>0\),
\begin{equation}\label{split}
 g(t)=g(y)+b(t)g(s),\qquad
 b(t)=\frac{1-zh(y)}{(1-\rho)z}>0 .
\end{equation}
The coefficient is positive and the two smaller arguments sum to \(t\).

\subsection{A sign near zero would persist}
As \(t\downarrow0\), dominated convergence gives \(y/t\to\rho\)
and \(h(t)\to\rho\). As \(u\to\infty\), \(z(u)\le G(u)\to0\)
by strict positivity of service. Thus \eqref{eq:h} gives
\(h(u)\to1-\pi(0)=\rho\). In particular \(g\) vanishes in the limit
at both ends of the positive half-line.

For any \(R>0\) the functions \(y/t\) and \(s/t\) extend continuously
to \([0,R]\) with values \(\rho\) and \(1-\rho\) at zero. Their
common upper bound \(q_R\) can therefore be chosen strictly below one.
After \(k\) successive substitutions in \eqref{split}, all remaining
arguments are at most \(q_R^kR\), and all coefficients are positive.
Consequently a strict sign on an interval \((0,\epsilon)\) would hold
everywhere. With that sign, \eqref{split} implies
\(\lvert g(t)\rvert\ge\lvert g(y)\rvert\). As \(t\to\infty\), the
left side tends to zero and the right side to \(\lvert g(1)\rvert>0\),
a contradiction. The same substitution argument propagates an identity
\(g=0\) near zero to the whole half-line.

\subsection{The second moment is forced}
Set \(L(t)=(1-G(t))/t\). Integrating \(e^{-tx}\) from zero to \(S\)
and taking expectations gives
\[
 L(t)=\int_0^\infty e^{-tx}\Prob(S>x)\,dx,\qquad
 \frac{g(t)}t=\frac{(L(t)-\rho)/t+\rho L(t)}{G(t)} .
\]
As \(t\downarrow0\), \((1-e^{-tx})/t\) increases to \(x\). Hence by
monotone convergence
\[
 \frac{\rho-L(t)}{t}\longrightarrow
 \int_0^\infty x\Prob(S>x)\,dx=\tfrac12\E S^2 .
\]
It follows that \(g(t)/t\to\rho^2-\tfrac12\E S^2\), where the limit
may initially be \(-\infty\). Every nonzero limit would give the
forbidden strict sign. Thus \(\E S^2=2\rho^2\) and \(g(t)=o(t)\).

\subsection{From first-order agreement to equality}
Since \(z=1-\rho t+o(t)\) and \(h(y)=\rho+o(t)\), we have
\(b(t)=1+O(t)\) at zero. Choose \(\epsilon>0\) and \(K_0\ge0\) so
that \(b(t)\le1+K_0t\) for \(0<t\le\epsilon\). With
\(r(t)=\lvert g(t)\rvert/t\), the identity \(y+s=t\) turns
\eqref{split} into the estimate
\[
 r(t)\le(1+K_0t)\max\{r(y),r(s)\}.
\]
Starting at \(t_0=t\le\epsilon\), take \(t_{j+1}\) to be an argument
attaining the maximum at \(t_j\). Then \(t_j\le q_\epsilon^j t\), so
\[
 r(t)\le r(t_n)\prod_{j=0}^{n-1}(1+K_0t_j)
       \le r(t_n)\exp\!\left(\frac{K_0t}{1-q_\epsilon}\right).
\]
The last expression tends to zero. Thus \(g\) vanishes near zero
and hence everywhere.

\begin{proof}[Proof of Theorem~\ref{thm:occ} and Corollary~\ref{thm:main}]
We have proved that the variance identity forces positive service and
\(h=\rho\), giving \(G(t)=(1+\rho t)^{-1}\). Uniqueness of Laplace
transforms identifies the exponential law. Conversely this law makes
\(g=0\), so \eqref{split} holds. Reversing the substitution gives
\eqref{eq:h} for every \(u>0\) and hence the variance identity.
This proves Theorem~\ref{thm:occ}. The occupation formula and the
tied-pair argument give the stationary extension at unit rate.
Returning to the original units divides service times by \(\lambda\)
and replaces a window of length \(t\) by one of length \(\lambda t\)
in the unit-rate model.
\end{proof}

\section{Formal verification}
The Lean~4 declaration for Theorem~\ref{thm:occ} is
\texttt{Daley.MG1.daley\_mg1\_iff}. It appears in \texttt{MG1ConvVar.lean}. For a probability
measure \(\mu\) on \(\R\) concentrated on \((0,\infty)\) with integrable
identity and mean below one, it equates the variance condition on all
positive real windows with \(\mu=\mathtt{expMeasure}(1/\operatorname{mean}\mu)\).
The independent sequences are unit exponential arrival gaps and services
of law \(\mu\). The measure \texttt{statMeasure} integrates elapsed time
over all the services in one busy period and the single idle period that follows, with total mass
normalised to one. From elapsed time \(r\) within a sojourn, the function
\texttt{depCount} counts subsequent departures whose times relative to
the sojourn start lie in \((r,r+t]\), continuing through future cycles.
Partitioning the integral in \eqref{occup} into these sojourns gives
exactly this count law.

The proof derives the transform identity in the model and proves both
directions. The independent replay used Lean~4.34.1 and the Mathlib
revision beginning \texttt{d13f23b723b8}. All 27 modules passed
\texttt{leanchecker}. The 309 audited declarations depend only on
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
The identification with a stationary process, the change of time units
and the exclusion of an atom at zero in Corollary~\ref{thm:main} are
written arguments.

\section{Concluding remarks}
The service law is identified at one fixed arrival rate by the full
variance curve. The second moment enters the proof as a consequence
of the curve at all scales. It forces the initial slope of the
transform deviation to vanish. The identity \eqref{split} controls the
remaining error because the two arguments add to the original one. The argument uses neither
independence of successive departures nor an assumption on the tail
beyond finite mean.

\backmattersection{Competing interests}
\nocompetinginterests
\backmattersection{Funding}
\nofunding
\backmattersection{Data and code availability}
The accompanying archives contain the manuscript sources, the Lean~4
proof, dependency versions, checksums and replay instructions.
\backmattersection{Use of AI tools}
The author used OpenAI's Astra 6.3 and Anthropic's Claude Fable 5.2 to
carry out their research strategy and assist with proof development,
Lean formalisation and manuscript preparation. The author takes full
responsibility for the content.

\end{document}